\documentclass[11pt,letterpaper]{article}
\usepackage[margin=.85in,top=.82in,bottom=.85in]{geometry}
\usepackage{graphicx,xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Garrett Parr},pdftitle={Minimum square polyomino puzzles for odd tiling counts from 103 to 201}}
\definecolor{ink}{HTML}{162F48}
\definecolor{leaf}{HTML}{096D69}
\newcommand{\kicker}[1]{{\sffamily\small\bfseries\color{leaf}#1}\par\vspace{4pt}\hrule\vspace{12pt}}
\newcommand{\head}[1]{\par\vspace{3pt}{\large\bfseries #1}\par}

\newcommand{\tile}[3]{\begin{minipage}{.214\linewidth}\centering\includegraphics[width=.92\linewidth]{b#1.pdf}\\[3pt]{\sffamily\bfseries #1}\quad{\small $#2\times #2$, $#3$ pcs}\end{minipage}}
\begin{document}\color{ink}
\kicker{COMPUTATIONAL COMBINATORICS \hfill PREPRINT / 30 DECEMBER 2026}
{\huge\bfseries Minimum square polyomino puzzles\\[2pt] for odd tiling counts from 103 to 201\par}
{\sffamily\bfseries Garrett Parr}\hfill{\small\sffamily Submitting contributor}\par
\textbf{Abstract.} For each odd integer $T$ from 103 to 201, we determine the smallest square admitting a polyomino puzzle with exactly $T$ tilings, then minimize the piece count on that square. The 50 targets have 68 optimal puzzles. Exactly 38 targets have a unique optimum. Forbidding holes changes 16 minima. We also count the 103-tiling example directly.

\head{1. The problem}
Friedman [1, question 2] asked for the smallest square puzzle with a prescribed number of solutions. Sopha [2, Table 2] reported minima for odd targets through 101. We use the model and symmetry reduction of [2, pp.~1--2]. A piece is an edge-connected set of unit cells, possibly with holes. Pieces may translate, rotate and reflect. A puzzle is a multiset of shapes up to these motions. A tiling is a partition of the board. Swapping congruent copies has no effect. A board symmetry gives a new tiling exactly when it changes the partition.

\head{Theorem 1 (computer-assisted)}
For every odd $T$ in $[103,201]$, the lexicographically least pair $(n,k)$ of board side and number of pieces is given in Table 1. In particular, $107,171,179$ have minimum pair $(10,16)$. Every other target in this range has minimum side at most nine.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{lrrrrr}
\hline
Minimum side & 6 & 7 & 8 & 9 & 10\\
Number of targets & 1 & 9 & 21 & 16 & 3\\
\hline
\end{tabular}
\end{center}

\begin{center}
\tile{103}{8}{13}\hfill\tile{107}{10}{16}\hfill\tile{177}{7}{9}\hfill\tile{189}{6}{13}
\end{center}
{\small\itshape Figure 1. A larger target need not require a larger square. Each caption gives the number of tilings, board dimensions and piece count. White seams separate pieces. Colors may repeat.}

\head{Example}
For $T=103$ the frame covers the outside ring and the four inner corner cells. Four X pentominoes, four dominoes and four single cells fill the remaining 32 cells. The solutions split into 18 symmetry classes, with $1+3\cdot2+4\cdot4+10\cdot8=103$ tilings. Only one inventory attains this minimum pair. The appendix gives a direct count.
\newpage
\kicker{PROOF \hfill THEOREM 1}
{\LARGE\bfseries 2. Exhaustive search\par}
\head{Why a fixed tiling suffices}
Let $D_4$ be the group of eight symmetries of the square. It acts on the tilings of any inventory. Orbit sizes divide eight, so an odd total requires at least one tiling fixed by the whole group [2, p.~2]. Such a tiling can permute congruent copies. We use this condition only to identify inventories. We count all their tilings.

\head{Encoding and completeness}
Number rows and columns from zero. Give the edge between $(r,c)$ and $(r,c+1)$ the bit index of [2, p.~2],
\[
j=\lfloor n/2\rfloor\min(r,n-1-r)+\min(c,n-2-c).
\]
Transpose vertical edges first. Row and column reversals account for both minima, and transposition exchanges directions. The $d=\lfloor n/2\rfloor\lceil n/2\rceil$ indices therefore correspond bijectively to edge orbits. A mask $M$ selects the orbits whose bits are one, counting bit zero from the least significant end. Take connected components, including isolated cells.

In a fixed tiling the full set of edges internal to pieces is a union of orbits. The components recover its pieces by connectivity. Conversely any mask gives a fixed partition. Normalize each component across its eight orientations by translating to the top left and keeping the least representation. Sort the shapes with multiplicity and discard duplicate inventories.

\head{Counting every placement}
As in [2, p.~2], for free cells $U$ and multiplicities $m$ choose the first free cell $u$. Write $P_a$ for the distinct placements of shape $a$. On reachable states the empty board gives one, and otherwise
\[
 F(U,m)=\sum_{a:m_a>0}\ \sum_{P\in P_a:\,u\in P\subseteq U} F(U\setminus P,m-e_a).
\]
Each completion places exactly one piece over $u$. These branches are disjoint and exhaustive. There is no multiplicity factor. One may instead branch over every position of a unique copy. Since all terms are nonnegative, capping each sum at 202 preserves every target here. The cutoff of 102 in [2] would merge them all.

\head{Minimum comparison}
The search tested 111,497 distinct inventories through side nine. Exactly three targets in our range are absent. None of the 33,571 candidate inventories on side ten with at most 15 pieces realizes those three targets. Table 1 gives a 16-piece witness for each. For every entry its mask attains the stated count and no earlier pair does. Sections 3--5 give the computational details. \hfill$\diamond$
\newpage
\kicker{RESULTS \hfill ALL 50 MINIMUM PAIRS}
{\LARGE\bfseries Table 1. Minimum side and piece count\par}
For a target $T$, the minimum board is $n\times n$ and the minimum number of pieces on that board is $k$. The decimal mask $M$ encodes one fully symmetric solution as described on page 2. A row supplies one example even if several inventories tie.
\begin{center}
\renewcommand{\arraystretch}{1.30}
\begin{tabular}{rrrr@{\hspace{36pt}}rrrr}
\hline
$T$& $n$ & $k$ & $M$ & $T$ & $n$ & $k$ & $M$\\\hline
\textcolor{leaf}{\textbf{103}} & 8 & 13 & 1695 & \textcolor{leaf}{\textbf{153}} & 7 & 14 & 173\\
\textcolor{leaf}{\textbf{105}} & 8 & 13 & 35685 & \textcolor{leaf}{\textbf{155}} & 9 & 22 & 406555\\
\textcolor{leaf}{\textbf{107}} & 10 & 16 & 1497391 & \textcolor{leaf}{\textbf{157}} & 7 & 17 & 2442\\
\textcolor{leaf}{\textbf{109}} & 8 & 22 & 40460 & \textcolor{leaf}{\textbf{159}} & 8 & 21 & 41892\\
\textcolor{leaf}{\textbf{111}} & 9 & 17 & 535229 & \textcolor{leaf}{\textbf{161}} & 8 & 13 & 19051\\
\hline
\textcolor{leaf}{\textbf{113}} & 8 & 13 & 13357 & \textcolor{leaf}{\textbf{163}} & 9 & 17 & 411322\\
\textcolor{leaf}{\textbf{115}} & 9 & 14 & 549439 & \textcolor{leaf}{\textbf{165}} & 7 & 13 & 669\\
\textcolor{leaf}{\textbf{117}} & 8 & 13 & 26005 & \textcolor{leaf}{\textbf{167}} & 9 & 13 & 951917\\
\textcolor{leaf}{\textbf{119}} & 9 & 13 & 886629 & \textcolor{leaf}{\textbf{169}} & 8 & 12 & 25661\\
\textcolor{leaf}{\textbf{121}} & 9 & 17 & 575703 & \textcolor{leaf}{\textbf{171}} & 10 & 16 & 1558863\\
\hline
\textcolor{leaf}{\textbf{123}} & 9 & 18 & 90909 & \textcolor{leaf}{\textbf{173}} & 8 & 13 & 1965\\
\textcolor{leaf}{\textbf{125}} & 8 & 38 & 33504 & \textcolor{leaf}{\textbf{175}} & 9 & 21 & 534990\\
\textcolor{leaf}{\textbf{127}} & 8 & 16 & 25870 & \textcolor{leaf}{\textbf{177}} & 7 & 9 & 2859\\
\textcolor{leaf}{\textbf{129}} & 8 & 13 & 39463 & \textcolor{leaf}{\textbf{179}} & 10 & 16 & 4528637\\
\textcolor{leaf}{\textbf{131}} & 7 & 10 & 1055 & \textcolor{leaf}{\textbf{181}} & 9 & 17 & 755821\\
\hline
\textcolor{leaf}{\textbf{133}} & 9 & 13 & 345725 & \textcolor{leaf}{\textbf{183}} & 7 & 13 & 2406\\
\textcolor{leaf}{\textbf{135}} & 9 & 14 & 541887 & \textcolor{leaf}{\textbf{185}} & 8 & 13 & 33399\\
\textcolor{leaf}{\textbf{137}} & 9 & 14 & 265197 & \textcolor{leaf}{\textbf{187}} & 7 & 29 & 2072\\
\textcolor{leaf}{\textbf{139}} & 8 & 21 & 253 & \textcolor{leaf}{\textbf{189}} & 6 & 13 & 281\\
\textcolor{leaf}{\textbf{141}} & 8 & 17 & 34133 & \textcolor{leaf}{\textbf{191}} & 8 & 13 & 42043\\
\hline
\textcolor{leaf}{\textbf{143}} & 9 & 22 & 531531 & \textcolor{leaf}{\textbf{193}} & 8 & 12 & 25885\\
\textcolor{leaf}{\textbf{145}} & 8 & 10 & 35423 & \textcolor{leaf}{\textbf{195}} & 8 & 13 & 17133\\
\textcolor{leaf}{\textbf{147}} & 8 & 16 & 5929 & \textcolor{leaf}{\textbf{197}} & 7 & 14 & 117\\
\textcolor{leaf}{\textbf{149}} & 9 & 17 & 727635 & \textcolor{leaf}{\textbf{199}} & 8 & 21 & 19479\\
\textcolor{leaf}{\textbf{151}} & 7 & 17 & 1126 & \textcolor{leaf}{\textbf{201}} & 9 & 17 & 576700\\
\hline
\end{tabular}
\end{center}
{\small\textbf{Reading the table.} The entry $125,8,38,33504$ means 125 tilings require side 8 and at least 38 pieces there. The next larger odd target, 127, also needs side 8, but only 16 pieces.}
\newpage
\kicker{SYMMETRIC EXAMPLES \hfill 103 TO 151 TILINGS}
{\LARGE\bfseries One arrangement for each puzzle\par}
{\small The captions give tilings, board dimensions and piece count. White seams separate pieces.}
\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b103.pdf}\\[-1pt]{\sffamily\bfseries 103}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b105.pdf}\\[-1pt]{\sffamily\bfseries 105}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b107.pdf}\\[-1pt]{\sffamily\bfseries 107}\\[-1pt]{\footnotesize $10\times10$, 16 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b109.pdf}\\[-1pt]{\sffamily\bfseries 109}\\[-1pt]{\footnotesize $8\times8$, 22 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b111.pdf}\\[-1pt]{\sffamily\bfseries 111}\\[-1pt]{\footnotesize $9\times9$, 17 pcs}\end{minipage}\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b113.pdf}\\[-1pt]{\sffamily\bfseries 113}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b115.pdf}\\[-1pt]{\sffamily\bfseries 115}\\[-1pt]{\footnotesize $9\times9$, 14 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b117.pdf}\\[-1pt]{\sffamily\bfseries 117}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b119.pdf}\\[-1pt]{\sffamily\bfseries 119}\\[-1pt]{\footnotesize $9\times9$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b121.pdf}\\[-1pt]{\sffamily\bfseries 121}\\[-1pt]{\footnotesize $9\times9$, 17 pcs}\end{minipage}\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b123.pdf}\\[-1pt]{\sffamily\bfseries 123}\\[-1pt]{\footnotesize $9\times9$, 18 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b125.pdf}\\[-1pt]{\sffamily\bfseries 125}\\[-1pt]{\footnotesize $8\times8$, 38 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b127.pdf}\\[-1pt]{\sffamily\bfseries 127}\\[-1pt]{\footnotesize $8\times8$, 16 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b129.pdf}\\[-1pt]{\sffamily\bfseries 129}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b131.pdf}\\[-1pt]{\sffamily\bfseries 131}\\[-1pt]{\footnotesize $7\times7$, 10 pcs}\end{minipage}\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b133.pdf}\\[-1pt]{\sffamily\bfseries 133}\\[-1pt]{\footnotesize $9\times9$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b135.pdf}\\[-1pt]{\sffamily\bfseries 135}\\[-1pt]{\footnotesize $9\times9$, 14 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b137.pdf}\\[-1pt]{\sffamily\bfseries 137}\\[-1pt]{\footnotesize $9\times9$, 14 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b139.pdf}\\[-1pt]{\sffamily\bfseries 139}\\[-1pt]{\footnotesize $8\times8$, 21 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b141.pdf}\\[-1pt]{\sffamily\bfseries 141}\\[-1pt]{\footnotesize $8\times8$, 17 pcs}\end{minipage}\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b143.pdf}\\[-1pt]{\sffamily\bfseries 143}\\[-1pt]{\footnotesize $9\times9$, 22 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b145.pdf}\\[-1pt]{\sffamily\bfseries 145}\\[-1pt]{\footnotesize $8\times8$, 10 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b147.pdf}\\[-1pt]{\sffamily\bfseries 147}\\[-1pt]{\footnotesize $8\times8$, 16 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b149.pdf}\\[-1pt]{\sffamily\bfseries 149}\\[-1pt]{\footnotesize $9\times9$, 17 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b151.pdf}\\[-1pt]{\sffamily\bfseries 151}\\[-1pt]{\footnotesize $7\times7$, 17 pcs}\end{minipage}\par\vspace{2pt}
\newpage
\kicker{SYMMETRIC EXAMPLES \hfill 153 TO 201 TILINGS}
{\LARGE\bfseries One arrangement for each puzzle\par}
{\small The captions give tilings, board dimensions and piece count. White seams separate pieces.}
\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b153.pdf}\\[-1pt]{\sffamily\bfseries 153}\\[-1pt]{\footnotesize $7\times7$, 14 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b155.pdf}\\[-1pt]{\sffamily\bfseries 155}\\[-1pt]{\footnotesize $9\times9$, 22 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b157.pdf}\\[-1pt]{\sffamily\bfseries 157}\\[-1pt]{\footnotesize $7\times7$, 17 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b159.pdf}\\[-1pt]{\sffamily\bfseries 159}\\[-1pt]{\footnotesize $8\times8$, 21 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b161.pdf}\\[-1pt]{\sffamily\bfseries 161}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b163.pdf}\\[-1pt]{\sffamily\bfseries 163}\\[-1pt]{\footnotesize $9\times9$, 17 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b165.pdf}\\[-1pt]{\sffamily\bfseries 165}\\[-1pt]{\footnotesize $7\times7$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b167.pdf}\\[-1pt]{\sffamily\bfseries 167}\\[-1pt]{\footnotesize $9\times9$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b169.pdf}\\[-1pt]{\sffamily\bfseries 169}\\[-1pt]{\footnotesize $8\times8$, 12 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b171.pdf}\\[-1pt]{\sffamily\bfseries 171}\\[-1pt]{\footnotesize $10\times10$, 16 pcs}\end{minipage}\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b173.pdf}\\[-1pt]{\sffamily\bfseries 173}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b175.pdf}\\[-1pt]{\sffamily\bfseries 175}\\[-1pt]{\footnotesize $9\times9$, 21 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b177.pdf}\\[-1pt]{\sffamily\bfseries 177}\\[-1pt]{\footnotesize $7\times7$, 9 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b179.pdf}\\[-1pt]{\sffamily\bfseries 179}\\[-1pt]{\footnotesize $10\times10$, 16 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b181.pdf}\\[-1pt]{\sffamily\bfseries 181}\\[-1pt]{\footnotesize $9\times9$, 17 pcs}\end{minipage}\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b183.pdf}\\[-1pt]{\sffamily\bfseries 183}\\[-1pt]{\footnotesize $7\times7$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b185.pdf}\\[-1pt]{\sffamily\bfseries 185}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b187.pdf}\\[-1pt]{\sffamily\bfseries 187}\\[-1pt]{\footnotesize $7\times7$, 29 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b189.pdf}\\[-1pt]{\sffamily\bfseries 189}\\[-1pt]{\footnotesize $6\times6$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b191.pdf}\\[-1pt]{\sffamily\bfseries 191}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\par\vspace{2pt}
\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b193.pdf}\\[-1pt]{\sffamily\bfseries 193}\\[-1pt]{\footnotesize $8\times8$, 12 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b195.pdf}\\[-1pt]{\sffamily\bfseries 195}\\[-1pt]{\footnotesize $8\times8$, 13 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b197.pdf}\\[-1pt]{\sffamily\bfseries 197}\\[-1pt]{\footnotesize $7\times7$, 14 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b199.pdf}\\[-1pt]{\sffamily\bfseries 199}\\[-1pt]{\footnotesize $8\times8$, 21 pcs}\end{minipage}\hfill\begin{minipage}{.181\linewidth}\centering\includegraphics[width=.84\linewidth]{b201.pdf}\\[-1pt]{\sffamily\bfseries 201}\\[-1pt]{\footnotesize $9\times9$, 17 pcs}\end{minipage}\par\vspace{2pt}
\newpage
\kicker{VERIFICATION \hfill ENUMERATION}
{\LARGE\bfseries 3. Two ways to exclude smaller puzzles\par}
\head{Primary enumeration}
For $n\leq9$ the program traverses all $2^d$ masks. For $n=10$ it branches on edge orbits. It omits an exclusion branch if an edge is already internal, and rejects leaves with any excluded edge internal to a component. Each fixed partition has a unique full internal edge set, so this loses none. With $c$ current components and $r$ orbits remaining, $c-8r>15$ excludes the branch because a single edge can reduce the component count by at most one.

Memoization uses the complete board and inventory state. At the root, for a shape occurring once, one can weight a representative placement by its orbit size, since symmetry gives bijections between the sets of completions. Fixing pieces at their sample positions counts a subset of tilings. A single subset reaching 202 suffices. Otherwise run the full recurrence without adding any subset counts.
\head{A second enumeration by successive merges}
The checker forms edge orbits directly by rotating and reflecting cell pairs. Begin with isolated cells and process the orbits in a fixed order. Join an orbit only if it merges components. Once a joining opportunity is declined, reject any later merge that brings the endpoints of that declined edge together. Record the root and each accepted merge once, subject to the piece bound. Skips emit nothing. Invariance makes the internal-edge test constant on each orbit.

To see uniqueness, fix a desired invariant partition. At every step where the endpoints are still separate, their membership in the same final piece forces a join. Declining such a join would permanently forbid that piece. Conversely joining across final pieces cannot be undone. The resulting path produces the desired partition, since every piece is connected. When no more joins are needed, the node itself represents the partition. On side ten, the same component lower bound applies.
\head{Parity and the reverse count}
Let $f$ count distinct fully fixed partitions of one inventory. The total count has the same parity as $f$. The checker excludes inventories with even $f$ and counts the remaining ones from the last cell backwards. It uses a cutoff of 203. The two programs share the symmetry lemma and the counting recurrence, but generate candidates separately. We match the sorted shapes, including multiplicities, after both runs.
\begin{center}
\small
\begin{tabular}{lrrr}
\hline
Sides & Inventories & Odd $f$ & Even $f$\\\hline
1--8 & 7,544 & 5,325 & 2,219\\
9 & 103,953 & 70,808 & 33,145\\
10, at most 15 pieces & 33,571 & 30,678 & 2,893\\\hline
Total & 145,068 & 106,811 & 38,257\\\hline
\end{tabular}
\end{center}
All 145,068 inventories matched. On the 106,811 odd cases the two counts agreed after applying the common cutoff of 202. For the 38,257 even cases, parity alone excludes all odd targets. A capped primary result in this group gives no separate parity information. The computed minima also agree with all 51 pairs for odd targets through 101 in [2]. Together these results show that exactly three odd targets from 1 to 201 require a square larger than side nine.
\newpage
\kicker{VERIFICATION \hfill SOLUTION SETS}
{\LARGE\bfseries 4. A separate symmetry calculation\par}
\head{Counting fixed tilings directly}
For each square symmetry $g$, split the legal placements of each shape into cycles under $g$. A $g$-fixed tiling uses either a complete cycle or none of it. Discard a cycle if its members overlap or exceed the supply of the shape. Each retained cycle covers its union of cells and consumes as many pieces as its length. Distinct cycles remain distinct even if they cover the same cells.

Branch on cycles covering an uncovered cell until the board and inventory are exhausted. A shape with just one copy may be placed first using its singleton cycles. The identity gives an uncapped recount of all tilings. The 50 totals and 350 nonidentity counts agree with the explicit lists. Burnside's lemma averages the eight fixed counts to give the number of symmetry classes.
\begin{center}
\small
\begin{tabular}{rrrrrr}
\hline
$T$ & Quarter turn & Half turn & Axis & Diagonal & Classes\\\hline
103 &3&7&9&5&18\\
107 &1&7&15&3&19\\
171 &1&7&15&3&27\\
179 &3&3&1&5&25\\\hline
7,600 &104&216&340&212&1,141\\\hline
\end{tabular}
\end{center}
{\small Counts are per group element. The final row sums over all 50 selected puzzles. Quarter turns, axial reflections and diagonal reflections each have weight two.}

Across the 50 chosen puzzles the numbers of orbits of sizes $1,2,4,8$ are $50,51,218,822$. Each odd count requires at least one orbit of size one, so every chosen puzzle has exactly one fully symmetric tiling.
\head{The three largest boards}
Each selected side-ten puzzle consists of four copies of each of four shapes. Their areas are $(1,2,8,14)$, $(1,2,4,18)$ and $(1,5,6,13)$ for $107,171,179$, respectively. The cycle check specifies these shapes explicitly, verifies that they agree with the masks and also counts the identity by the cycle method. The resulting totals are exactly $107,171,179$.

\head{Reproduction and provenance}
Appendix B describes the computation. Garrett Parr initiated and directed the project. OpenAI ChatGPT and its delegated agents developed the arguments, wrote and ran the C++ and Python programs, searched the literature and prepared the manuscript and figures. Further AI-generated programs reproduced all 50 minima. No part has yet been independently checked and understood by a human. No priority is claimed for individual constructions.

\head{References}
{\small
[1] Erich Friedman, \emph{Math Magic}, August 2011, question 2.\\
\url{https://erich-friedman.github.io/mathmagic/0811.html}

[2] Jadyn Sopha, \emph{Minimum square polyomino puzzles with odd solution counts through 101}, Hexagon 2612.01476v1, 12 December 2026.\\
\url{https://hexagonmath.org/2612.01476v1}}
\newpage
\kicker{CLASSIFICATION \hfill OPTIMAL INVENTORIES}
{\LARGE\bfseries 5. When is the best puzzle unique?\par}
\textbf{Theorem 2.} The 50 targets have 68 optimal inventories. Exactly 38 targets admit a unique optimum. Every optimal inventory has exactly one fully symmetric tiling. In particular, the illustrated puzzle for 103 is unique at its minimum pair, while the one for 179 is one of five.

\head{Completing the last level}
For the three targets requiring side ten, the exclusion search ends just short of the winning piece count. Repeat the side-ten enumeration of Section 3 with bound 16, using $c-8r>16$ for pruning. At exactly 16 pieces there are 6,214 fixed partitions giving 3,874 further inventories. Of these, 2,208 have odd fixed frequency. Count all 3,874 up to 202. The numbers giving $107,171,179$ are respectively $1,3,5$. A separate uncapped placement search lists all $1,515$ tilings across these nine puzzles.

For each target keep every inventory at its minimum pair. Each occurs in the fixed-partition enumeration exactly once, measured by the full internal edge set, not by arbitrary masks. This enumeration includes every possible optimizer by the odd-count argument. Table 2 lists all ties. Each entry is a full internal-edge mask and reconstructs a different multiset. A mask in Table 1 may omit redundant edges.\hfill$\diamond$

\begin{center}
\textbf{Table 2. All targets with more than one optimum}\\[7pt]
\renewcommand{\arraystretch}{1.18}\small
\begin{tabular}{rrrl}
\hline
$T$ & $n$ & $k$ & Masks of all optimal inventories\\\hline
111 & 9 & 17 & 633117, 666301\\
121 & 9 & 17 & 788411, 837847, 868957\\
133 & 9 & 13 & 353917, 759261\\
135 & 9 & 14 & 542143, 600623\\
171 & 10 & 16 & 1558863, 1564077, 4935023\\
173 & 8 & 13 & 4013, 12265\\
175 & 9 & 21 & 599930, 735694\\
179 & 10 & 16 & 4528637, 4696623, 4698703, 4938191, 5577469\\
181 & 9 & 17 & 755821, 894539\\
185 & 8 & 13 & 37751, 39613\\
195 & 8 & 13 & 17133, 61177\\
201 & 9 & 17 & 754795, 838844, 959781\\
\hline
\end{tabular}
\end{center}

\head{Checks on coverage}
A second construction partitions a triangular region of cell representatives and lifts connected parts by reflections. Its full argument is in the supplement. It agrees on all 233,203 fixed partitions through side nine and all 6,214 at side ten with 16 pieces. Across the 148,942 candidate inventories, a second set of capped counts agrees after matching complete normalized shapes with multiplicities. The checks share the mathematical reduction in Section 2.

\newpage
\kicker{VARIANT \hfill PIECES WITHOUT HOLES}
{\LARGE\bfseries 6. What changes if holes are forbidden?\par}
Test each piece in isolation. Pad its bounding rectangle with one layer of empty cells. A hole is a vacant cell that cannot reach the outside layer by horizontal or vertical unit steps through vacant cells. The empty ring is connected and every path to infinity must reach it, so this finite test is exact.

\textbf{Theorem 3.} If no piece may have a hole, the minimum pair stays the same for 34 targets. Ten require a larger square and six require more pieces on the same square. Table 3 gives all changes and one witness for each.
\begin{center}
\textbf{Table 3. Minima changed by the hole restriction}\\[6pt]
\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{rrrr}
\hline
$T$ & Original $(n,k)$ & Hole-free $(n,k)$ & Witness mask\\\hline
103 & $(8,13)$ & $(9,17)$ & 704925\\
109 & $(8,22)$ & $(9,17)$ & 214949\\
113 & $(8,13)$ & $(9,17)$ & 563773\\
115 & $(9,14)$ & $(9,21)$ & 414898\\
123 & $(9,18)$ & $(9,21)$ & 276683\\
125 & $(8,38)$ & $(9,17)$ & 577114\\
131 & $(7,10)$ & $(8,17)$ & 38457\\
135 & $(9,14)$ & $(9,17)$ & 898337\\
137 & $(9,14)$ & $(9,17)$ & 562843\\
139 & $(8,21)$ & $(9,17)$ & 460439\\
143 & $(9,22)$ & $(9,33)$ & 525938\\
145 & $(8,10)$ & $(8,17)$ & 46353\\
153 & $(7,14)$ & $(8,21)$ & 45145\\
155 & $(9,22)$ & $(10,17)$ & 29119195\\
173 & $(8,13)$ & $(9,17)$ & 272861\\
197 & $(7,14)$ & $(9,17)$ & 759907\\
\hline
\end{tabular}
\end{center}
\head{Proof}
Sopha [2, p.~3] gives a hole-free example for 71. Here the restriction depends only on shapes and preserves each retained count. We take all inventories through side nine and those with at most 16 pieces on side ten. Of these, 1,670 realize a target. Test every shape in these inventories by flood fill. Of the 68 original optima, 46 pass. Taking the least surviving pair for each target settles 49 cases, since all earlier pairs were covered. The supplement lists the witnesses, including alternatives when a displayed puzzle in Table 1 contains a hole.

Only 155 is absent after filtering. The mask $29119195$ gives a $10\times10$ puzzle with one $4\times4$ square, four octominoes, eight pentominoes and four trominoes. Its pieces have no holes. The uncapped recurrence gives 155 tilings, also recovered by the identity calculation of Section 4. Fixing the square gives 30 completions per corner, 8 per position one diagonal step inward, 3 at the center and zero elsewhere. The search already excludes every pair preceding $(10,17)$. We make no uniqueness claim at this pair.\hfill$\diamond$

\newpage
\kicker{APPENDIX A \hfill A DIRECT COUNT}
{\LARGE\bfseries Why the first puzzle has 103 tilings\par}
The frame spans the board and has all eight symmetries, so its position is forced. It leaves a $6\times6$ square with its four corners removed. We must place four X pentominoes, four dominoes and four single cells.

\head{Seven choices for the four centers}
Number the rows and columns of the inner $4\times4$ square from 1 to 4. Every X has its center here. Two crosses are disjoint exactly when their centers are at Manhattan distance at least three. Thus each of the four $2\times2$ quadrants contains exactly one center.

\begin{center}
\begin{minipage}{.31\linewidth}\centering\includegraphics[width=.90\linewidth]{caseA.pdf}\\[3pt]\textbf{A.} Four corners\end{minipage}\hfill
\begin{minipage}{.31\linewidth}\centering\includegraphics[width=.90\linewidth]{caseB.pdf}\\[3pt]\textbf{B.} One inner center\end{minipage}\hfill
\begin{minipage}{.31\linewidth}\centering\includegraphics[width=.90\linewidth]{caseC.pdf}\\[3pt]\textbf{C.} Four side centers\end{minipage}
\end{center}
{\small\itshape Figure 2. Each panel shows the region inside the frame. White dots mark X centers. Dark dots represent the twelve remaining cells. A line joins two cells that can hold a domino.}

\textbf{A.} If all centers are corners of the $4\times4$ square, there is one arrangement.

\textbf{B.} If any center is in the middle $2\times2$, use symmetry to put it at $(2,2)$. The upper right and lower left centers must then be $(1,4)$ and $(4,1)$. Only $(4,4)$ is left in the last quadrant. There are four choices for the inner center.

\textbf{C.} Otherwise, some center is on a side away from a corner. Put it at $(1,2)$ by symmetry. The distance condition forces $(2,4)$, then $(4,3)$, then $(3,1)$. Quarter turns preserve this set and reflection gives its only other orientation.

\head{Counting domino placements}
Four disjoint edges place the dominoes and leave four single cells. Let the coefficient of $x^j$ count choices of $j$ disjoint edges. Disconnected components contribute separate factors. A path on $m$ vertices has polynomial $P_m=P_{m-1}+xP_{m-2}$ with $P_0=P_1=1$, by considering its first vertex. A four-cycle has polynomial $1+4x+2x^2$.

\begin{center}
\begin{tabular}{clrr}
\hline
Case & Polynomial from Figure 2 & Coefficient of $x^4$ & Arrangements\\\hline
A & $(1+x)^4(1+4x+2x^2)$ & 29 & 1\\
B & $(1+x)^2(1+6x+10x^2+4x^3)$ & 18 & 4\\
C & $(1+x)^4$ & 1 & 2\\\hline
\end{tabular}
\end{center}
The total is $1\cdot29+4\cdot18+2\cdot1=\mathbf{103}$. This proves the count for the displayed puzzle. The minimality and uniqueness claims use the exhaustive search.
\newpage
\kicker{APPENDIX B \hfill REPRODUCIBILITY}
{\LARGE\bfseries How to check the computation\par}
\head{From a mask to a puzzle}
The least significant bit in a mask is bit zero. For example, $1695$ selects bits $0,1,2,3,4,7,9,10$. The formula in Section 2 on an $8\times8$ board yields connected components of areas $32,5,5,5,5,2,2,2,2,1,1,1,1$. These are the pieces in Appendix A. To compare puzzles, normalize each piece separately and sort the results with repetitions. Comparing the full masks instead can miss a tie or count a single puzzle twice.

\head{Search boundaries}
The following are counts of partitions fixed by the full group and of distinct inventories represented by those partitions. All piece counts are included on sides one through nine.
\begin{center}
\small\renewcommand{\arraystretch}{1.1}
\begin{tabular}{lrrr}
\hline
Range & Fixed partitions & Inventories & Odd fixed frequency\\\hline
Sides 1--8 & 15,643 & 7,544 & 5,325\\
Side 9 & 217,560 & 103,953 & 70,808\\
Side 10, $k\leq15$ & 36,734 & 33,571 & 30,678\\
Side 10, $k=16$ & 6,214 & 3,874 & 2,208\\\hline
Total & 276,151 & 148,942 & 109,019\\\hline
\end{tabular}
\end{center}
An unpruned comparison forms edge orbits by geometric transformations and tries both decisions for every orbit. At a leaf it keeps the mask exactly when every internal edge is selected. Only then does it impose the piece limit. This traverses $2^{25}$ leaves on side ten. The recovered partitions agree individually after relabeling pieces by first appearance.

\head{Counting safeguards}
The primary search stores at most 100 board bits in an unsigned 128-bit integer. A remaining multiplicity $m_i$ is a digit of radix $1+m_i^{\rm initial}$. The program checks the product fits before multiplication. A cache lookup compares the full state and the inventory identifier within the run. Overwriting a cache entry can require recomputation. It cannot identify unequal states. When the search reaches a cutoff its answer is a lower bound. Interrupted searches do not provide counts.

\head{The extra witness for 155}
Fix the $4\times4$ square and scan the board row by row. At the first vacant cell try each remaining type and each placement whose earliest cell is that cell. Reject overlaps and cells inside the reserved square. Positions already passed cannot affect the future. Thus paths with identical coverage ahead of the scan and identical remaining supplies can be combined by adding their counts. The final empty state counts exactly the completions at that offset. Summing over the 49 square positions yields $4\cdot30+4\cdot8+3=155$.

\head{Files}
The code, data and additional verification programs are available at\\
\url{https://github.com/garrettp02/square-jigsaw-103-201}.\\
In the supplement, \texttt{results.tsv} gives the minima and \texttt{coord/optimal.tsv} lists all 68 unrestricted optima. Run \texttt{bash review.sh --full} after extraction to regenerate the main comparisons. Checking the stored tables alone cannot establish completeness.
\end{document}